\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[
  letterpaper,
  textwidth=6.38in,
  textheight=9.14in,
  centering,
  headheight=13pt,
  headsep=17pt,
  footskip=26pt
]{geometry}
\usepackage{amssymb}
\usepackage[expansion=basictext]{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Scott Duke Kominers},
  pdftitle={Short Sums of Distinct Divisors of Factorials},
  pdfsubject={Factorials, primorials and short sums of divisors}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\prm}[1]{#1\mathord{\#}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\wt}{\lambda}

\newcommand{\Mod}[1]{\nobreak\mkern6mu(\mathrm{mod}\mkern5mu #1)}
\newcommand{\resmod}{\nobreak\mkern4mu\mathrm{mod}\mkern4mu}

\title[Short Sums of Distinct Divisors of Factorials]
  {Short Sums of Distinct Divisors of Factorials}

\author{Scott Duke Kominers}

\address{Harvard Business School; Department of Economics and Center of
  Mathematical Sciences and Applications, Harvard University; and
  a16z Frontier Research}

\email{kominers@fas.harvard.edu}

\date{December 21, 2026 $\cdot$ Preliminary Version}



\begin{document}

\frenchspacing

\begin{abstract}
We show that the least $k$ for which every integer in $[1,n!]$
is a sum of at most $k$ distinct positive divisors of $n!$ is of
order $(\log n)^2$. More generally, if $N\mid n!$ and every prime
up to~$n$ divides $N$, then every integer in $[1,N]$ is a sum of
$O((\log n)^2)$ distinct divisors of $N$.
\end{abstract}

\maketitle

\section{Introduction}

For integers $N\ge2$ and $0\le R\le N$, we write $k_N(R)$ for the
least number of distinct positive divisors of $N$ with sum $R$.
We allow the empty sum for $R=0$ and set $k_N(R)=\infty$ if there
is no such representation. We put
\[
  h(N)=\max_{1\le R\le N}k_N(R).
\]
An integer $N$ for which $h(N)<\infty$ is said to be \emph{practical}.
We write $\prm{x}=\prod_{p\le x}p$ for the \emph{primorial} of $x$.
All logarithms are natural.

Erd\H os~\cite[Problem~8]{E} showed that $h(n!)\le n-1$ for $n\ge2$.
He asked whether $h(n!)=n^{o(1)}$ and, more strongly, whether
$h(n!)\le(\log n)^{O(1)}$ (see also~\cite[Part~I, Problem~13]{E95}).
These are parts~(b) and~(c), respectively, of Problem~18 on
Bloom's list~\cite{Bloom}.

Tenenbaum and Yokota~\cite[Lemma~4]{TY} showed that
$h(n!)\ll_\varepsilon n/(\log n)^{1/2-\varepsilon}$ for every
$\varepsilon>0$, and Hughes~\cite[Theorem~1]{H} obtained the bound
$h(n!)\le(2\log 2+o(1))n/\log n$.

Kohlmeyer and Kruer~\cite{KK} answered the first of Erd\H os's
questions in the affirmative. By constructing representations
modulo powers of $2$, Howe, Huffman, Kohlmeyer, and
Kruer~\cite[Theorem~1]{HHKK} showed that $h(n!)\ll(\log n)^9$,
answering the second question as well. Vinnor~\cite[Theorem~1.1]{V}
used squarefree moduli to improve this bound to
$O((\log n)^3\log\log n)$.

Meanwhile, as Hughes~\cite[Remark~2]{H} and Vinnor~\cite[Section~1]{V}
observed, a counting argument gives $h(n!)\gg(\log n)^2$.
Indeed, for practical $N$ we can adjoin zeros to obtain
representations of length $h(N)$, whence
\[
  N\le(1+\tau(N))^{h(N)},
\]
where $\tau(N)$ denotes the number of positive divisors of $N$.
For $N=n!$ the lower bound follows since $\log(n!)\sim n\log n$
and $\log\tau(n!)\ll n/\log n$ by a theorem of Erd\H os, Graham,
Ivi\'c, and Pomerance~\cite[Theorem~1]{EGIP}.

In this paper we obtain a matching upper bound in the following
more general setting.

\begin{theorem}\label{main}
For $n\ge2$ and $\prm{n}\mid N\mid n!$, we have $h(N)\ll(\log n)^2$.
In particular, $h(n!)\asymp(\log n)^2$.
\end{theorem}

Thus the upper bound holds, for example, for $N=\prm{n}$ and
$N=\operatorname{lcm}(1,\ldots,n)$.\footnote{The latter case was
raised by
\href{https://www.erdosproblems.com/forum/thread/18\#post-9035}
  {\texttt{must4f4isik}}
in the discussion of Problem~18 on Bloom's forum~\cite{Bloom}.}

\begin{samepage}
To see how the case of primorials enters the proof, write
$N=FP$, where $P=\prm{n}$. For $1\le R\le N$ we have
\[
  R=Fz+y,\qquad 0\le z\le P,\qquad 0\le y<F.
\]
If $z$ is a sum of distinct divisors of $P$, then multiplying
each by $F$ gives distinct divisors of $N$, all larger than $y$.
Thus we may represent $z$ and $y$ separately.
\end{samepage}

We will use the following estimate for an initial interval both
to bound $h(P)$ and to represent the digits of $y$ in a mixed
radix expansion.

\begin{proposition}\label{local}
There is an absolute constant $a>0$ such that, for all sufficiently
large $m$, every integer $1\le y\le e^{am}$ is a sum of
$O(\log m\log\log m)$ distinct divisors of $\prm{(2m)}$.
For every fixed $0<\varepsilon<1$ and all sufficiently large $m$,
$O_\varepsilon(\log m)$ terms suffice for
$1\le y\le\exp(m^{1-\varepsilon})$.
\end{proposition}

\subsection*{Outline of the proof}

To prove Proposition~\ref{local} we will first represent residue
classes modulo a product $M$ of primes in $(m/2,m]$.
Following Vinnor~\cite[Proposition~4.1]{V}, we replace some of
the prime factors of $M$ by smaller primes. From multiples of
the resulting integers we form two families of sums, each
representing more than half the residues modulo $M$. Adding one
sum from each family, we can therefore represent every residue.

For $m^4\le y\le e^{am}$ we choose $M$ so that the representative
$Z$ of $y$ satisfies
\[
  0\le Z<y,\qquad 1\le (y-Z)/M<m^4.
\]
We can then represent the quotient greedily. To treat the
full interval $[1,P]$ we repeat the reduction, now representing
residues modulo a divisor $M'$ of $M$ and leaving the remaining
primes for the next step. This saves a factor of $\log\log n$
at each intermediate step and gives $h(P)\ll(\log n)^2$.
We prove the covering estimate in Sections~\ref{modulus}--\ref{trees}
and apply it to both intervals in Section~\ref{squarefree}.

For the remainder $y$ in $R=Fz+y$, an expansion with $O(\log n)$
digits and Proposition~\ref{local} give
$h(N)\ll(\log n)^2\log\log n$ (Proposition~\ref{near}).
If $O(\log m)$ summands sufficed throughout $[1,e^{am}]$ in
Proposition~\ref{local}, this would already give Theorem~\ref{main}.
We do not know whether this strengthening of Proposition~\ref{local}
holds.

We instead choose the radices in reverse order to remove the
factor $\log\log n$. If $M$ is the last radix in a product $D$,
the last digit contributes a multiple of $D/M$. It suffices to
represent a translate of these multiples modulo $D$, since we
can compensate for the translation when representing the
remaining digits. In Sections~\ref{powers} and~\ref{primecover}
we show how to choose $M$ so that the integers admitting short
representations cover such a translate. The number of summands
we need for each digit depends on the prime factors still available.
In Section~\ref{finish} we show that the total is $O((\log n)^2)$
and pass from the resulting congruence to an equality.

\section{Reduction to a covering problem}\label{modulus}

Suppose that $M'\mid A$ and $1\le y\le A$. We first seek a sum
$Z<y$ of distinct divisors of $A$ such that $Z\equiv y\Mod{M'}$.
Omitting terms divisible by $M'$ if necessary, we may assume that
no term of $Z$ is divisible by $M'$. We now have
\[
  y=Z+M'u,\qquad u=(y-Z)/M'.
\]
If we represent $u$ by distinct divisors of $A/M'$, multiplication
by $M'$ gives divisors of $A$ distinct from all the terms of $Z$.
This is a variant of the argument in the note posted by
Price~\cite[Lemma~2.2]{Price} (see also van Doorn and
GPT-6 Astra Pro~\cite[Lemma~3.1]{vD}).

Kohlmeyer and Kruer~\cite[Proposition~4.1 and Section~5]{KK}
used residues modulo powers of $2$ to reduce the representation
problem for factorials to one for smaller integers.
Howe, Huffman, Kohlmeyer, and Kruer~\cite[Sections~4--5]{HHKK}
obtained all the required residues by adding two sets, each
containing more than half the residue classes. We use the
squarefree moduli of Vinnor~\cite[Proposition~4.1]{V}, with
the additional restriction that the summands themselves
be squarefree.

\subsection*{The summands}

We use disjoint sets of primes to replace factors of the modulus,
to vary the residues, and to distinguish the summands.

Let $n$ be sufficiently large and $\sqrt{n}/2\le x\le n$.
Let $\mathcal{P}$ be the set of primes in $(x/4,x/2]$ and put
$J=|\mathcal{P}|$. For a nonempty set $Q=\{q_1<\cdots<q_k\}$ of
primes in $(x/2,n]$, put $M=\prod_{q\in Q}q$. We identify
$\mathbb{Z}/M\mathbb{Z}$ with $\prod_{j=1}^k\F_{q_j}$ by the
Chinese remainder theorem.

To vary the coordinates in a nonempty set $S\subset Q$, put
$r=|S|$, $M_S=\prod_{q\in S}q$, and
\begin{equation}\label{family}
  A_S=\left\{
    \frac{M}{M_S}\prod_{p\in I}p:
    I\subset\mathcal{P},\ |I|=r
  \right\}.
\end{equation}
Replacing the $r$ primes in $S$ by $r$ smaller primes gives
$\binom{J}{r}$ distinct integers below $M$. Their residues
modulo $M$ are therefore distinct, and each has zero coordinates
outside $S$.

Let $\mathcal{C}$ consist of the squarefree positive integers up to
$n$ with prime factors at most $n^{2/5}$. As $n^{2/5}<x/4$, each
is coprime to every element of $A_S$.

For some absolute integer $K\ge16$ we have $|\mathcal{C}|\ge2n/K$.
Indeed, consider the products $p_1p_2d$ with
$n^{1/3}<p_1<p_2\le n^{2/5}$ prime and $d\le n/(p_1p_2)$ squarefree.
They are distinct since $d<n^{1/3}$. For each pair of primes there
are $\gg n/(p_1p_2)$ choices of $d$ by $\sum_{j\ge2}j^{-2}<1$.
The bound follows on summing over the pairs, since partial
summation gives $\sum_{n^{1/3}<p\le n^{2/5}}1/p\sim\log(6/5)$.

For $c$ chosen uniformly from $\mathcal{C}$ and $t$ coprime to
$M$, we have
\begin{equation}\label{cap}
  \max_{v\in\F_q}\Pr(tc\equiv v\Mod{q})\le K/q\qquad(q\in Q),
\end{equation}
since a residue class modulo $q$ contains at most $1+n/q\le2n/q$
positive integers up to $n$.
For $x=n$ we may simply take all squarefree positive integers
up to $n/4$ as $\mathcal{C}$. There are at least $n/16$ of them,
distinct modulo each $q\in Q$, so that~\eqref{cap} holds with
$K=16$.

For distinct primes $t_1,\ldots,t_s\in(x/2,2x]$ outside $Q$,
$\varnothing\ne S_i\subset Q$, and $c_i\in\mathcal{C}$, consider
the sums
\begin{equation}\label{row}
  \sum_{i=1}^s t_i c_i X_i,\qquad X_i\in A_{S_i}.
\end{equation}
Each summand divides $M\prm{(x/2)}\prod_i t_i$ and is at most
$2n^2M$. Since $t_i$ divides only the $i$-th summand, sums using
disjoint sets of primes $t_i$ have no terms in common.

\subsection*{The covering estimate}

For Proposition~\ref{local} we need the full modulus $M$.
In Proposition~\ref{primorial} and Lemma~\ref{many} we can use
fewer summands by omitting some of the primes of $Q$.

\begin{lemma}\label{partial}
Suppose that $1\le k\le J/(8K)$. There exist a positive integer $s$
and nonempty sets $S_1,\ldots,S_s\subset Q$ such that for each
choice of distinct primes $t_i\in(x/2,2x]$ outside $Q$, we can
choose $c_i\in\mathcal{C}$ so that the sums~\eqref{row} represent
more than half the residues modulo $M$. We may take
\begin{equation}\label{fullcost}
  s\ll 1+(\log n)\log\frac{\log J}{\log(J/(2Kk))}
    \ll\log n\log\log n.
\end{equation}
For each $0<\eta\le1/2$, there is a product $M'$ of at least
$(1-\eta)k$ primes of $Q$ for which the same conclusion holds
modulo $M'$ with $s\ll(\log n)\log(2/\eta)$.
\end{lemma}

We will prove Lemma~\ref{partial} in Section~\ref{trees}.
For now, let $M'$ denote either $M$ or the divisor given by
the second assertion. Apply the lemma to two disjoint sets
of $s$ primes $t_i$. The resulting sets $U,V$ of residues
satisfy $U\cap(y-V)\ne\varnothing$ for every $y$, since
$|U|+|V|>M'$. Adding the two corresponding sums and omitting
terms divisible by $M'$ gives
\begin{equation}\label{lift}
  Z\equiv y\Mod{M'},\qquad 0\le Z\le4sn^2M.
\end{equation}
Here $Z$ is a sum of at most $2s$ distinct divisors of
$M\prm{(x/2)}\prod_{i=1}^{2s}t_i$, none divisible by $M'$.
The upper bound on $Z$ uses $M$ even when $M'<M$.

\section{Averaging over the coefficients}\label{choices}

To prove Lemma~\ref{partial} we will choose subsets
$E_i\subset A_{S_i}$ and average over the multipliers $c_i$.
We need the expected number of residues represented by
$\sum_i t_i c_i X_i$, with $X_i\in E_i$, to exceed half
the modulus. We give the estimate for an arbitrary modulus,
as we will also apply it to products of prime powers
in Section~\ref{primecover}.

Let $M$ be a positive integer and fix an ordering of its prime
divisors. By the \emph{coordinate at $p$} of a residue modulo $M$
we mean its reduction modulo $p^k$, where $p^k\parallel M$.
For sets $E_i\subset\mathbb{Z}/M\mathbb{Z}$ and coefficients $C_i$
put
\[
  \sum_i C_i E_i=\left\{\sum_i C_i X_i:X_i\in E_i\right\}.
\]
The coefficients $C_i$ in the following lemma are independent,
although the coordinates of each $C_i$ need not be.
When $M$ is squarefree we need probability bounds only for
residues modulo each prime dividing $M$. For general $M$ we
need such bounds modulo each prime power dividing $M$.

\begin{lemma}\label{mix}
For $1\le i\le s$, let $X_i$ be uniform on a nonempty set
$E_i\subset\mathbb{Z}/M\mathbb{Z}$ and let $C_i$ be a random unit
modulo $M$. Assume that all $2s$ variables are independent.
For every $D=p^j\mid M$ with $j\ge1$, suppose that
\[
  \Pr(X_i\equiv v\Mod{D}\mid\text{earlier coordinates of }X_i)
    \le\alpha_i(D),\qquad
  \Pr(C_i\equiv v\Mod{D})\le\rho_i(D)
\]
for every residue $v$ and every choice of coordinates preceding $p$
that occurs with positive probability. Put
\[
  H_D=D\alpha_1(D)\prod_{i=2}^s\min\{1,D\alpha_i(D)\rho_i(D)\}.
\]
Then
\[
  \frac{1}{M}\E_C\left|\sum_i C_i E_i\right|
  \ge 1-\frac{1}{2}\sum_{p^k\parallel M}
    \left(\sum_{j=1}^k H_{p^j}\right)^{1/2}.
\]
\end{lemma}

\begin{proof}
Put $Y=\sum_i C_i X_i$ and $V_C=\sum_i C_i E_i$, so that
$\Pr(Y\in V_C)=1$. For a uniform residue $Y'$ independent of $C$
we have $\Pr(Y'\in V_C)=\E_C|V_C|/M$. We estimate the difference
between these probabilities by replacing the coordinates of $Y$
one at a time.

Fix $p^k\parallel M$ and condition on all coordinates of the $X_i$
preceding $p$. For $D=p^j$, $1\le j\le k$, let
$\phi_i(a)=\E\exp(2\pi\mathrm{i}aX_i/D)$ under this conditioning.
By orthogonality,
\[
  \sum_{a\resmod D}|\phi_i(a)|^2
  =D\sum_{v\resmod D}\Pr(X_i\equiv v\Mod{D})^2
  \le D\alpha_i(D).
\]
For $p\nmid a$, multiplication by $a$ permutes the residues
modulo $D$, so
\[
  \E_{C_i}|\phi_i(aC_i)|^2
  =\sum_{c\resmod D}\Pr(C_i\equiv c\Mod{D})\,|\phi_i(ac)|^2
  \le\rho_i(D)\sum_{b\resmod D}|\phi_i(b)|^2
  \le D\alpha_i(D)\rho_i(D).
\]
This expectation is also at most $1$. For $i=1$ we sum over $a$
instead. Since $C_1$ is a unit, for each fixed $C_1$ we have
$\sum_{a\resmod D,\,p\nmid a}|\phi_1(aC_1)|^2\le D\alpha_1(D)$.
Taking expectations over $C_2,\ldots,C_s$ first and using
independence, we obtain
\[
  \E_C\sum_{\substack{a\resmod D\\p\nmid a}}
    \prod_{i=1}^s|\phi_i(aC_i)|^2\le H_D.
\]

For fixed $C=(C_i)$ let $\mu_C$ be the conditional distribution of
$Y$ modulo $p^k$. Its Fourier coefficient at $a/p^j$ is
$\prod_i\phi_i(aC_i)$. As $j$ runs from $1$ to $k$ and $a$ runs
through the units modulo $p^j$, these fractions index the nontrivial
characters exactly once. Parseval's identity gives
\[
  \E_C\,p^k\sum_{v\resmod p^k}(\mu_C(v)-p^{-k})^2
  \le\sum_{j=1}^k H_{p^j}.
\]
By Cauchy--Schwarz in $v$ and $C$, the expected \emph{total variation
distance} from the uniform distribution satisfies
\[
  \frac{1}{2}\E_C\sum_{v\resmod p^k}|\mu_C(v)-p^{-k}|
  \le\frac{1}{2}\left(\sum_{j=1}^k H_{p^j}\right)^{1/2}.
\]

We now replace the coordinates of $Y$ by independent uniform
residues, beginning with the last, and consider the probability
that the resulting vector belongs to $V_C$. At the step for $p$,
condition on $C$ and the preceding coordinates of the $X_i$.
The preceding coordinates of $Y$ are then fixed, and the later
coordinates have already been replaced by independent uniform
residues. Hence the probability in question changes by at most
the total variation distance between $\mu_C$ and the uniform
distribution modulo $p^k$.

Since $C$ is independent of the preceding coordinates of the $X_i$,
we can average first over $C$ and then over these coordinates.
Summing the bounds over $p$ proves the lemma, as the probability
starts at $1$ and ends at $\E_C|V_C|/M$.
\end{proof}

\begin{remark}
For fixed $C$ and preceding coordinates, two independent choices
of the $X_i$ from their conditional distributions give the same
sum modulo $p^k$ with probability $\sum_v\mu_C(v)^2$. Thus
\[
  \sum_v(\mu_C(v)-p^{-k})^2=\sum_v\mu_C(v)^2-p^{-k}
\]
is the excess of this \emph{collision probability} over that of
the uniform distribution.

The Cauchy--Schwarz estimate passing from this excess to total
variation is the same one used in the proof of the
\emph{leftover hash lemma}. Summing the errors over successive
coordinates is analogous to the argument for successive blocks
of variables (see Chung, Mitzenmacher, and
Vadhan~\cite[Lemmas~4.7--4.8 and Theorem~4.9]{CMV}).
For the collision probability itself the usual estimate need
not hold. For instance, a random linear form on $\F_p^2$ with
independent uniform coefficients takes the same value at two
distinct points with probability $1/p$. For coefficients chosen
independently and uniformly from $\F_p^\times$, this probability
is $1/(p-1)$ at $(1,0)$ and $(0,1)$. For our restricted choices
of coefficients we use the Fourier estimate in Lemma~\ref{mix}.
\end{remark}

\section{The covering estimate for squarefree moduli}\label{trees}

We return to Lemma~\ref{partial}. For the sums~\eqref{row},
\eqref{cap} gives the bound on the coefficients $C_i=t_i c_i$
in Lemma~\ref{mix}. We still need bounds on the conditional
probabilities for the $X_i$.
The cardinality $\binom{J}{r}$ of $A_S$ alone does not tell us how
many choices we have at each prime. In a set of pairs $(u,f(u))$,
for instance, the second coordinate is determined by the first,
however large the set may be.

\subsection*{Weights at the primes}

We will pass to subsets $E_i\subset A_{S_i}$ in which the
number $b_{ij}$ of choices at $q_j$ is independent of the
preceding residues. The choices themselves may depend on those
residues. Each choice at $q_j$ then has $\prod_{\ell>j}b_{i\ell}$
continuations, so for $X_i$ uniform on $E_i$ each of the $b_{ij}$
choices has conditional probability $1/b_{ij}$.

Choose the $c_i$ independently and uniformly from $\mathcal{C}$.
In Lemma~\ref{mix} we can take $\alpha_i(q_j)=1/b_{ij}$ and
$\rho_i(q_j)=K/q_j$. Put $\wt(b)=\log\max\{1,b/K\}$.
Since $1/b\le\min\{1,K/b\}=e^{-\wt(b)}$, we obtain
\begin{equation}\label{weights}
  H_{q_j}\le q_j e^{-W_j},\qquad W_j=\sum_{i=1}^s\wt(b_{ij}).
\end{equation}
If $W_j\ge3\log n$ at every prime $q_j$, then $H_{q_j}\le n^{-2}$,
so the expected proportion of residues represented modulo $M$ is
at least $1-k/(2n)>1/2$. For $M'<M$ we will restrict the choices
at the omitted primes to preserve the conditional probabilities
at the remaining ones.

\subsection*{The contribution of one summand}

For a nonempty finite set $A$ of $r$-tuples, let $\mathcal{B}(A)$
be the set of vectors $b=(b_1,\ldots,b_r)$ of positive integers
for which there is a nonempty subset $E\subset A$ with exactly
$b_j$ choices for the $j$-th coordinate after each initial segment
of length $j-1$ occurring in $E$. We say that $E$ \emph{realizes}
$b$. By Salo and T\"orm\"a~\cite[Definition~5.6 and Proposition~5.7]{ST},
\begin{equation}\label{count}
  |\mathcal{B}(A)|=|A|.
\end{equation}
In their game one player offers $b_j$ symbols at step $j$
and the other chooses one. The first player can guarantee an
outcome in $A$ precisely when $A$ contains a subset realizing
$b$.\footnote{Equivalently, in the \emph{lex game} of
Felszeghy, R\'ath, and R\'onyai~\cite{FRR}, one player forbids
$b_j-1$ symbols at step $j$ and the other must choose a symbol
allowing a winning continuation. The latter player can force
an outcome in $A$ exactly when $b\in\mathcal{B}(A)$.}

Here we use~\eqref{count} to bound the total weight contributed
by one summand. In Section~\ref{powers} we use it with different
weights to count choices of digits modulo prime powers.

\begin{lemma}\label{prune}
For every nonempty finite set $A$ of $r$-tuples, there exists
$b\in\mathcal{B}(A)$ such that
\[
  \sum_{j=1}^r\wt(b_j)\ge\frac{1}{2}\log\frac{|A|}{(2K)^r}.
\]
\end{lemma}

\begin{proof}
Since $\sum_{b\ge1}e^{-2\wt(b)}\le K+K^2\int_K^\infty x^{-2}\,dx=2K$,
we have
\[
  \sum_{b\in\mathcal{B}(A)}\exp\left(-2\sum_{j=1}^r\wt(b_j)\right)
  \le(2K)^r.
\]
By~\eqref{count} at least one term is at most $(2K)^r/|A|$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{partial}]
Lemma~\ref{prune} gives a lower bound on the sum of the weights.
To obtain the required bound at each prime separately, we use
each new summand only at the primes where the weight is still
less than $3\log n$.

Initially $W_j=0$ for all $j$. At each step put
\[
  S=\{q_j:W_j<3\log n\},\qquad r=|S|.
\]
If $r>0$, project $A_S$ onto the coordinates in $S$, in their
original order. As every omitted coordinate is zero, the projection
is injective. Apply Lemma~\ref{prune} to this projection and
choose a subset realizing the resulting vector. Reinsert the zero
coordinates to obtain the next set $E_i$, with $S_i=S$. At
primes outside $S$ we have $b_{ij}=1$ and $\wt(b_{ij})=0$.
Thus by~\eqref{family} the increase in $\sum_j W_j$ is at least
\begin{equation}\label{gain}
  \frac{1}{2}\log\left(\binom{J}{r}/(2K)^r\right)
  \ge\frac{r}{2}\log\frac{J}{2Kr}.
\end{equation}

Since $r$ need not decrease at each step, put
\[
  v=\sum_{q_j\in S}\left(1-\frac{W_j}{4\log n}\right).
\]
As long as $r>0$, we have $r/4<v\le r$. Each $W_j$ increases by at
most $\log q_j\le\log n$ in one step. Thus when $q_j$ leaves $S$,
its contribution to $v$ would still be nonnegative at the new weight.
Writing $v'$ for the new value of $v$, we obtain from~\eqref{gain}
\[
  v-v'\ge\frac{r\log(J/(2Kr))}{8\log n}
    \ge\frac{v\log(J/(2Kv))}{8\log n}.
\]
The second inequality holds because $x\log(J/(2Kx))$ is increasing
on $(0,J/(8K)]$ and $v\le r\le k\le J/(8K)$.

Since $\log(J/(2Kv))\ge\log4$, each step decreases $v$ by a
proportion $\gg1/\log n$. Starting with $v=k$, we reach
$v\le\eta k/4$ and hence $r\le\eta k$ in
$O((\log n)\log(2/\eta))$ steps.

For $M'=M$ we use the dependence of the proportional decrease
on $v$. Put $\zeta=\log(J/(2Kv))$ for $v>0$. If $v'>0$, then
\[
  \zeta'-\zeta=\log(v/v')\ge(v-v')/v\ge\zeta/(8\log n).
\]
Initially $\zeta=\log(J/(2Kk))\ge\log4$. As long as $S$ is
nonempty we have $v>1/4$ and hence $\zeta<\log J$. Thus
$(1+1/(8\log n))^{s-1}\log(J/(2Kk))<\log J$ if we take $s$
steps, giving~\eqref{fullcost}.

In either case let $M'$ be the product of the primes in
$Q\setminus S$ when we stop. In each $E_i$ keep just one
choice at each omitted prime for each preceding initial segment.
The omitted coordinates are now determined by the preceding retained
ones. On projecting onto the coordinates of $M'$, the numbers
$b_{ij}$ at the retained primes are therefore unchanged. As
$W_j\ge3\log n$ at these primes,~\eqref{weights} and
Lemma~\ref{mix} give the required $c_i$ for each choice of
the $t_i$.
\end{proof}

\section{Sums of divisors of primorials}\label{squarefree}

In proving Proposition~\ref{local}, we will choose $M$ so that
a single reduction leaves a quotient smaller than $m^4$.
The following bound suffices for this quotient and will also
give the initial cases of Theorem~\ref{main}.

\begin{lemma}\label{greedy}
For $n\ge2$, $\prm{n}\mid A\mid n!$, and $1\le u\le A$, we have
\[
  k_A(u)\le 1+\lfloor\log_2 u\rfloor.
\]
\end{lemma}

\begin{proof}
Write $A=\prod_{j=1}^r p_j^{a_j}$, where $p_1<\cdots<p_r$ are
all the primes up to $n$. By Bertrand's postulate,
$p_j\le2\prod_{i<j}p_i^{a_i}$ for all $j$. Thus consecutive
divisors of $A$ have ratio at most $2$ by the criterion
in Weingartner~\cite[Section~1]{W}. The greedy step of Tenenbaum
and Yokota~\cite[Lemma~4]{TY}, in the form of
Hughes~\cite[Lemma~1]{H}, gives distinct summands and reduces
each positive remainder by at least half. Thus at most
$1+\lfloor\log_2 u\rfloor$ steps suffice.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{local}]
Put $P_1=\prm{(m/4)}$. For large $m$ we have $P_1>m^4$.
Thus for $1\le y<m^4$, Lemma~\ref{greedy} with
$n=\lfloor m/4\rfloor$ and $A=P_1$ gives the stronger bound
$k_{P_1}(y)\ll\log m$.

Suppose now that $m^4\le y\le e^{am}$. Take $n=x=m$ in
Section~\ref{modulus}. Take the longest initial segment $Q$ of the
primes in $(m/2,m]$ with product $M\le y/m^3$. For a sufficiently
small fixed $a>0$ we have
\[
  m^3M\le y<m^4M,\qquad 1\le k\le J/(8K).
\]
Indeed, $m\le y/m^3$ and the prime number theorem gives
$J\sim m/(4\log m)$. Thus the first $\lfloor J/(8K)\rfloor$
primes in $(m/2,m]$ have product $\exp((1/(32K)+o(1))m)>y/m^3$.
By maximality of $Q$ the next prime $q$ satisfies $mM\ge qM>y/m^3$.

Apply Lemma~\ref{partial} with $M'=M$. We can choose $2s$
distinct primes $t_i\in(m,2m]$, as there are $\gg m/\log m$
such primes and $s\ll\log m\log\log m$. By~\eqref{lift} we obtain
a sum $Z$ of at most $2s$ distinct divisors of $\prm{(2m)}$ with
\[
  Z\equiv y\Mod{M},\qquad 0\le Z\le4sm^2M<m^3M\le y.
\]
Thus $u=(y-Z)/M$ is a positive integer less than $m^4$.
By Lemma~\ref{greedy} we can represent $u$ by $O(\log m)$
distinct divisors of $P_1$. Since $MP_1\mid\prm{(2m)}$ and no
term of $Z$ is divisible by $M$, multiplying these divisors by
$M$ and adjoining the terms of $Z$ gives the desired representation.

If $y\le\exp(m^{1-\varepsilon})$, then $(m/2)^k\le M\le y$,
so $k\ll m^{1-\varepsilon}/\log m$. Thus
$\log(J/(2Kk))\gg_\varepsilon\log m$ and~\eqref{fullcost}
gives $s\ll_\varepsilon\log m$.
\end{proof}

\medskip

For the full interval $[1,\prm{n}]$, we will use the second part
of Lemma~\ref{partial} with $\eta=1/2$. Each intermediate reduction
now costs $O(\log n)$ terms. Primes omitted at one step can be used
again at the next. For Proposition~\ref{near} we will want a
sharper estimate when $R$ is small. Put
\[
  L=\log n,\qquad \eta_N(R)=1+\log(N/R)\quad(1\le R\le N).
\]

\begin{proposition}\label{primorial}
For $P=\prm{n}$ we have $h(P)\ll L^2$. More precisely, for
sufficiently large $n$ and $1\le R\le P$,
\[
  k_P(R)\ll L\left(
    \log\left(2+\frac{n}{\eta_P(R)}\right)+\log L
  \right).
\]
\end{proposition}

\begin{proof}
We first prove $h(P)\ll L^2$ by induction on $n$.
Fix a sufficiently small constant $0<\epsilon<1/8$. At each stage
we are to represent an integer $1\le R\le A$, where
\[
  A=\prm{x}\prod_{q\in Q_0}q,\qquad
  Q_0\subset\{q\text{ prime}:x<q\le n\},\qquad
  |Q_0|\le4\epsilon x/\log n.
\]
Initially $x=n$ and $Q_0$ is empty. Whenever $R\le e^{ax/3}$,
Proposition~\ref{local} with $m=\lfloor x/2\rfloor$ finishes the
representation in $O(L\log L)$ terms.

Suppose $R>e^{ax/3}$ and $x>\sqrt{n}$. Put $x'=(1-\epsilon)x$
and take $Q$ to consist of $Q_0$ together with all primes in
$(x',x]$. By the prime number theorem this interval contains at most
$3\epsilon x/\log n$ primes. Thus for small enough $\epsilon$,
\[
  k\le7\epsilon x/\log n\le J/(8K),\qquad M\le e^{7\epsilon x}.
\]
Apply Lemma~\ref{partial} with $\eta=1/2$ and take
$t_i\in(x/2,3x/4]$. These primes are less than $x'$ and hence
outside $Q$, and there are $\gg x/\log x$ of them. For $s\ll L$,
\eqref{lift} gives a sum $Z$ of at most $2s$ distinct divisors of
$A$ such that
\[
  Z\equiv R\Mod{M'},\qquad 0\le Z\le4sn^2M<e^{ax/3}<R,
\]
where we have taken $7\epsilon<a/3$.

Replace $(A,R,x)$ by $(A/M',(R-Z)/M',x')$. The new set $Q_0$
consists of the primes of $Q$ not dividing $M'$, so its size is at
most $7\epsilon x/(2\log n)\le4\epsilon x'/\log n$. Multiplying the
new summands by $M'$ will distinguish them from the terms of $Z$.

After $O(L)$ steps we either finish or reach
$(1-\epsilon)\sqrt{n}\le x\le\sqrt{n}$. In the latter case, if
$Q_0\ne\varnothing$ and $R>e^{ax/3}$, take $Q=Q_0$ and use the same
argument with $M'=M$. This removes all primes in $Q_0$ at a cost of
$O(L\log L)$ terms. We can now apply induction to
$\prm{\lfloor x\rfloor}$.
We used at most $CL^2$ terms before invoking induction, for an
absolute constant $C$. Since $\log x\le L/2$, it suffices to take
the implied constant at least $4C/3$ and large enough for the
finitely many initial cases, by Lemma~\ref{greedy}.

\medskip

For the more precise estimate, let $R_0$ be the original integer.
Each step replaces $A/R$ by $A/(R-Z)\ge A/R$. Thus throughout
the construction
\[
  \eta_P(R_0)\le 1+\log A
  \le 1+\log(\prm{x})+|Q_0|\log n\ll x.
\]
As $x$ decreases geometrically from $n$, there are only
$O(\log(2+n/\eta_P(R_0)))$ steps of cost $O(L)$ before we finish
with $O(L\log L)$ terms or invoke induction. If we reach
$x\le\sqrt{n}$, then $\eta_P(R_0)\ll\sqrt{n}$ and the estimate
$O(L^2)$ already suffices.
\end{proof}

\section{Mixed radix expansions}\label{radix}

We return to the case $\prm{n}\mid N\mid n!$. As in the
introduction, write $P=\prm{n}$, $N=FP$, and $R=Fz+y$, where
$1\le R\le N$ and $0\le y<F$. Each factorization
$F=A_1\cdots A_s$ into positive integers gives a \emph{mixed radix
expansion}
\begin{equation}\label{digits}
  R=Fz+\sum_{i=1}^s F_i y_i,\qquad
  F_i=\prod_{j<i}A_j,\qquad
  0\le y_i<A_i,\qquad
  0\le z\le P.
\end{equation}
We have numbered the digits from least to most significant.
As in Kohlmeyer and Kruer~\cite[Section~6]{KK},
Howe, Huffman, Kohlmeyer, and Kruer~\cite[Section~6]{HHKK},
and Vinnor~\cite[Section~4]{V}, we may represent the digits separately.
Indeed, if we write $y_i$ as a sum of distinct divisors of $A_iP$,
multiplication by the \emph{place value} $F_i$ gives divisors of
$N$ in $[F_i,F_iA_i)$. These intervals are disjoint and lie
below $F$, whereas multiplying the terms of a representation of
$z$ by $F$ gives terms at least $F$.

Henceforth let $n$ be sufficiently large. Fix a small absolute
constant $\theta>0$ and put
\[
  T=\theta n,\qquad P_0=\prm{(n/4)}.
\]
We choose $\theta$ small enough that Proposition~\ref{local} with
$m=\lfloor n/8\rfloor$ gives a representation of every positive
integer up to $e^{4T}$ by $O(L\log L)$ distinct divisors of $P_0$.

We give the estimate for the remainder with a general divisor
$A$ of $n!$ in place of $F$. We will use it first with $A=F$
and then, in Section~\ref{finish}, with the product of the radices
left after the last digits have been chosen.

\begin{proposition}\label{near}
For $A\mid n!$ and $0\le y<A$, we have
\begin{equation}\label{ordinary}
  k_{AP_0}(y)\ll\left(1+\frac{\log(1+y)}{n}\right)L\log L.
\end{equation}
For $\prm{n}\mid N\mid n!$ and $1\le R\le N$,
\begin{equation}\label{individual}
  k_N(R)\ll L\log\left(2+\frac{n}{\eta_N(R)}\right)
    +\left(1+\frac{\log R}{n}\right)L\log L.
\end{equation}
In particular, $h(N)\ll L^2\log L$.
\end{proposition}

\begin{proof}
For $A\mid n!$, group the prime factors of $A$, with multiplicity,
into successive products at most $e^T$, ending each group when the
next factor would make the product exceed $e^T$. All but the last
product then exceed $e^T/n$.

Use these products as radices for $0\le y<A$. The place value of
each nonzero digit is at most $y$. Since successive place values grow
by a factor greater than $e^T/n$, at most $O(1+n^{-1}\log(1+y))$
digits are nonzero. Represent each digit by distinct divisors of $P_0$
and scale as in~\eqref{digits}. This proves~\eqref{ordinary}.

Now take $A=F$, so that $AP_0\mid N$. If $z>0$, then
$P/z\ge N/R$, whence $\eta_P(z)\ge\eta_N(R)$. Thus
Proposition~\ref{primorial} and~\eqref{ordinary} give
\eqref{individual}, as $y\le R$. For $z=0$ we need
only~\eqref{ordinary}. Finally, $\log R\le nL$, giving the bound
for $h(N)$.
\end{proof}

For example, if $N=P$ and $0<\varepsilon<1$ is fixed, we have
$k_P(R)\ll_\varepsilon L\log L$ for $1\le R\le P^{1-\varepsilon}$.
For $N=n!$, the bound~\eqref{individual} already gives
$k_N(R)\ll L^2$ for $1\le R\le(n!)^{1/\log L}$. The extra factor
$\log L$ in our bound for $h(N)$ arises because we have allowed
$O(L\log L)$ summands for each of $O(L)$ digits.

\section{Choosing the last radix}\label{powers}

In Proposition~\ref{near} we chose the radices first and then
represented every possible digit. We now start with a large
set of integers admitting short representations and choose a
radix for which these representations will suffice.

Let $M\mid D\mid F$ and put $D'=D/M$. In a mixed radix expansion
modulo $D$ with last radix $M$, the last digit contributes one
of $0,D',\ldots,(M-1)D'$. We may equally well use a translate of
this set. Indeed, suppose that $UM\mid D$ and that the image of
$\Sigma$ modulo $UM$ consists of all residues congruent to $a$
modulo $U$. Then $U\mid D'$ and
\begin{equation}\label{coset}
  \frac{D'}{U}\Sigma\equiv\frac{D'}{U}a+D'\mathbb{Z}\Mod{D}.
\end{equation}
Thus if $w\equiv r-(D'/U)a\Mod{D'}$, then $w+(D'/U)\Sigma$
contains a representative of $r$ modulo $D$. This allows us to
choose $U$, $M$, and $\Sigma$ before choosing the remaining radices.

In Section~\ref{finish} we start with $D=D_0\mid F$. At each step
we choose $UM\mid B\mid D$ with $\log M\gg n$ and replace $D$
by $D/M$. Since $\log D_0\le n\log n$, we need only $O(\log n)$
steps.

Throughout this section and the next assume that
\[
  L^{-1/3}\le\beta\le1,\qquad
  \delta=\beta/12,\qquad
  B\mid n!,\qquad
  T/2\le\log B\le T,\qquad
  n^\beta\le p\le n/4\quad(p\mid B).
\]
Recall that $L=\log n$, $T=\theta n$, $P=\prm{n}$, and
$P_0=\prm{(n/4)}$. Our estimates are uniform in $\beta$.

The following lemma gives the translate in~\eqref{coset}.
The lower bound $n^\beta$ on the primes dividing $B$ determines
our bound on the number of summands. We use different primes
$t_i>n/2$ for different digits to keep the summands distinct,
since none of these primes divides $F$.

\begin{lemma}\label{cosetsums}
For every choice of $20$ distinct primes $t_i\in(n/2,n]$, there are
positive integers $U,M$ with $UM\mid B$ and $\log M\ge T/8$ and a set
$\Sigma\subset[1,e^{2T}]\cap\mathbb{Z}$ whose image modulo $UM$ is
a coset of $U\mathbb{Z}/UM\mathbb{Z}$. Each element of $\Sigma$ is a
sum of $O(L\log(2/\beta))$ distinct divisors of $P$, each with
a unique prime factor above $n/2$ belonging to
$\{t_1,\ldots,t_{20}\}$.
\end{lemma}

We will first find a large set of short sums (Lemma~\ref{many})
and then choose $U$ and $M$ from their residues modulo the
prime powers dividing $B$ (Lemma~\ref{trim}). In
Section~\ref{primecover} we will apply Lemma~\ref{mix} modulo
$M$ to obtain the required coset.

\subsection*{Counting short sums}

Since distinct residues give distinct sums, we may count sums
up to $B$ by applying Lemma~\ref{partial} with a squarefree
modulus that need not divide~$B$.

\begin{lemma}\label{many}
There is a set $S\subset[1,B]\cap\mathbb{Z}$ with
$\log|S|\ge(1-\delta/20)\log B$ such that each element of $S$ is
a sum of $O(L\log(2/\beta))$ distinct divisors of $P_0$.
\end{lemma}

\begin{proof}
In the construction of Section~\ref{modulus} take $x=n/8$ and let
$Q$ be the longest initial segment of the primes in $(x/2,x]$ with
product $M_0\le B/n^5$.
As in the proof of Proposition~\ref{local}, for sufficiently small
$\theta$ we have $1\le k\le J/(8K)$ and $\log M_0=\log B-O(L)$.

Apply Lemma~\ref{partial} with $\eta=\delta/100$ and primes
$t_i\in(x,2x]$. Write $M'_0$ for the divisor of $M_0$ given by
the lemma and $S$ for the set of sums~\eqref{row} so obtained.
Each has $s\ll L\log(2/\beta)$ terms dividing $P_0$, since $2x=n/4$,
and is at most $2sn^2M_0<B$. The sums represent more than $M'_0/2$
residues modulo $M'_0$. Since $k\log(n/16)<\log M_0\le\log B$,
we have $\log(M_0/M'_0)\le\eta kL\le2\eta\log B$. Hence
\[
  \log|S|\ge\log M'_0-\log2
  \ge(1-2\eta)\log B-O(L)\ge(1-\delta/20)\log B,
\]
where we used $L=o(\delta\log B)$.
\end{proof}

\subsection*{Digits modulo prime powers}

Write $B=\prod_{p\mid B}p^{\ell_p}$. We order the primes increasingly
and the base-$p$ digits at each prime from least to most significant.
Thus the first $j$ digits at $p$ specify a residue modulo $p^j$.
For Lemma~\ref{mix} we need many choices for these digits at every
$j$, even after fixing the coordinates at all smaller primes.

The bound in Lemma~\ref{many} allows $S$ to lie in a single
residue class modulo some $p\mid B$. Here we use the translate
in~\eqref{coset}. By fixing the first $u$ digits at $p$, we may
include $p^u$ in $U$ and use the remaining digits for $M$.

\begin{lemma}\label{trim}
Suppose that $S\subset[1,B]\cap\mathbb{Z}$ and
$\log|S|\ge(1-\delta/20)\log B$. There are positive integers $U,M$
with $UM\mid B$ and $\log M\ge\frac{1}{4}\log B$, and a subset
$S'\subset S$ in a single class $a_0$ modulo $U$, such that
\[
  E=\{(s-a_0)/U\resmod M:s\in S'\}
\]
has the following property. At each $p^k\parallel M$ the number
$b_{pi}$ of choices for the $i$-th digit at $p$ is independent of
all preceding digits in the indicated order, and
\begin{equation}\label{prefix}
  \prod_{i=1}^j b_{pi}\ge p^{(1-\delta)j}\qquad(1\le j\le k).
\end{equation}
\end{lemma}

\begin{proof}
We will consider the primes in decreasing order. At each prime
$p$ we either fix enough initial digits to obtain~\eqref{prefix}
or discard $p$. By counting the choices left at smaller primes
we will bound the product of the discarded prime powers.

Initially $A$ consists of the $|S|$ distinct digit vectors
of the elements of $S$ modulo $B$. At the step for $p$ the vectors
in $A$ record the digits at the primes at most $p$.
Each consists of a prefix $x$ at the smaller primes followed by
an $\ell$-tuple of digits at $p$, where $\ell=\ell_p$.

For each such $x$, let $A_x$ be the set of $\ell$-tuples following
$x$ in $A$. For $b\in\{1,\ldots,p\}^\ell$, put
$X_b=\{x:b\in\mathcal{B}(A_x)\}$. By~\eqref{count},
\[
  |A|=\sum_x|A_x|=\sum_b|X_b|
  \le\left(\sum_{i=1}^p\frac{1}{i}\right)^\ell
    \max_b\left(|X_b|\prod_{i=1}^\ell b_i\right).
\]
Choose a maximizing $b$ and, for each $x\in X_b$, a subset of
$A_x$ realizing $b$. Since
$\delta\log p\ge\beta^2L/12\ge L^{1/3}/12$, the harmonic sum is at
most $1+\log p\le p^{\delta/8}$. Thus
\begin{equation}\label{retained}
  |X_b|\prod_{i=1}^\ell(b_i/p)\ge|A|p^{-\ell-\delta\ell/8}.
\end{equation}

The numbers of choices at $p$ are now independent of the
choice of $x\in X_b$. To determine the number of digits to fix,
choose $u$ minimizing
\[
  \prod_{i=1}^u\frac{b_i}{p^{1-\delta}}\qquad(0\le u\le\ell)
\]
with the empty product equal to $1$. Comparing the products
through $u$ and $u+j$ gives
\[
  \prod_{i=u+1}^{u+j}b_i\ge p^{(1-\delta)j}
  \qquad(1\le j\le\ell-u).
\]

If $u\le\ell/2$, we retain $p$. For each $x\in X_b$, the chosen
subset of $A_x$ contains $\prod_{i=1}^u b_i$ different
initial strings of length $u$. Averaging over the $p^u$ possible
strings, we can fix one occurring for at least
$|X_b|\prod_{i=1}^u(b_i/p)$ prefixes $x$. We retain these prefixes
and, for each, all continuations of the fixed string in the
chosen subset of $A_x$. These continuations realize
$(b_{u+1},\ldots,b_\ell)$.

If $u>\ell/2$, we discard $p$ and continue with all of $X_b$.
Comparison with the empty product gives
\[
  \prod_{i=1}^\ell(b_i/p)\le\prod_{i=1}^u(b_i/p)
  \le p^{-\delta u}\le p^{-\delta\ell/2}.
\]
The retained prefixes form $A$ for the next step. In both cases
their number is at least the right side of~\eqref{retained}, with
a further factor $p^{\delta\ell/2}$ if we discard $p$.
The final set contains only the empty prefix, so multiplication
of these bounds gives
\[
  1\ge\frac{|S|}{B^{1+\delta/8}}
    \exp\left(
      \frac{\delta}{2}\sum_{p\ \mathrm{discarded}}\ell_p\log p
    \right).
\]
Since $\log|S|\ge(1-\delta/20)\log B$, we get
$\sum_{p\ \mathrm{discarded}}\ell_p\log p\le(7/20)\log B$.
At each retained prime we fixed at most half the digits. Thus,
taking both products over the retained primes and writing $u_p$
for the chosen $u$, we have
\[
  U=\prod p^{u_p},\qquad
  M=\prod p^{\ell_p-u_p},\qquad
  UM\mid B,\qquad
  \log M\ge\tfrac{1}{4}\log B.
\]

\medskip

We now reverse the order, starting with the empty prefix
and constructing $S'$ one prime at a time. At each retained
prime $p$, extend each current prefix $x$ by the fixed string
and all its selected continuations in $A_x$. At each discarded
prime, extend each $x$ by a single element of $A_x$. The digits
at discarded primes are thus determined by the preceding retained
digits. Deleting them and the fixed strings leaves exactly the
prescribed number of choices at each remaining digit.

The fixed strings specify $a_0$ modulo $U$. At a retained prime $p$,
write $u=u_p$, $U=p^u V$, $s=c+p^u w$, and $a_0=c+p^u d$, where
$c$ represents the common initial string. Then
\[
  (s-a_0)/U\equiv V^{-1}(w-d)\Mod{p^{\ell_p-u}}.
\]
This map of $w$ is a bijection modulo every $p^j$ with
$1\le j\le\ell_p-u$. It thus preserves the number of choices
at each digit and hence the inequalities~\eqref{prefix}.
\end{proof}

\section{Representing the last digit}\label{primecover}

To obtain the coset in Lemma~\ref{cosetsums} we will argue as
in Section~\ref{modulus}. After subtracting the common residue
$a_0$ in Lemma~\ref{trim} and dividing by $U$, it suffices to
find two families of sums, each representing more than half
the residues modulo $M$.

\begin{proof}[Proof of Lemma~\ref{cosetsums}]
Take $S$ from Lemma~\ref{many} and $U,M,a_0,S',E$ from
Lemma~\ref{trim}. Then $\log M\ge(\log B)/4\ge T/8$ and
$S'\equiv a_0+UE\Mod{UM}$.

\medskip
\noindent\emph{Choice of the multipliers.}
The sums representing the elements of $S'$ use only divisors
of $P_0=\prm{(n/4)}$. We may therefore multiply them by primes
in $(n/3,n/2]$ to vary their residues and by the prescribed primes
$t_i\in(n/2,n]$ to distinguish the summands. We will choose the
multipliers in
\begin{equation}\label{sigma}
  \Sigma=\sum_{i=1}^{20} t_i C_i S'
\end{equation}
so that the sum over $1\le i\le10$ represents more than half the
residues in its coset, and likewise for $11\le i\le20$.

Take each $C_i$ to be a product of $g=\lceil3n^{1-\beta}\rceil$
distinct primes in $(n/3,n/2]$. Since $gL=o(n)$, there are enough
primes and $\log C_i=o(n)$. As $S'\subset[1,B]$ and $B\le e^T$,
the sums in~\eqref{sigma} are at most $e^{2T}$. For $s\in S'$,
multiplying each divisor of $P_0$ in a representation of $s$
by $t_i C_i$ gives a divisor of $P$ whose only prime factor
above $n/2$ is $t_i$. In particular, the representations for
different $i$ have no summands in common.

\medskip
\noindent\emph{Distribution modulo prime powers.}
Choose $C$ uniformly from these products of $g$ primes. We claim
that for $D=p^j\mid M$ with $j\ge1$,
\begin{equation}\label{atom}
  \max_{v\resmod D}\Pr(C\equiv v\Mod{D})
  \le p^{-1/3}D^{-\beta/6}.
\end{equation}
Choose the primes successively without replacement. If $D<n$, fix
all but the last prime. The product of the fixed primes is a unit
modulo $D$, so a prescribed value of $C$ modulo $D$ determines the
residue of the last prime. Among the $\gg n/L$ remaining primes,
at most $1+n/D$ lie in this class. The probability is therefore
$O(L/D)$, which is at most $D^{-1/2}$ for large $n$ since
$\log D\ge\beta L\ge L^{2/3}$. This suffices as $p\le D$ and
$\beta\le1$.

If $D\ge n$, put $r=\lfloor\log D/L\rfloor$. Writing $v_p(m)$
for the exponent of $p$ in $m$, we have
\[
  1\le r\le j\le v_p(n!)\le n/(p-1)\le g.
\]
Fix all but the last $r$ primes. These $r$ primes form a uniform
subset of the $J'\gg n/L$ available primes. Their possible products
are distinct integers less than $n^r\le D$ and remain distinct
modulo $D$ after multiplication by the fixed product. Thus each
residue has probability at most $\binom{J'}{r}^{-1}$.

Since $r\le g$, $\log D\le2rL$, and $\beta L\ge L^{2/3}$, we have
\[
  \log\binom{J'}{r}\ge r\log(J'/r)
  \ge r(\beta L-O(\log L))\ge(\beta/3)\log D.
\]
Also $\binom{J'}{r}\ge J'\ge p^{2/3}$ since $g=o(J')$. Taking the
geometric mean of the two lower bounds proves~\eqref{atom}.

\medskip
\noindent\emph{Covering the coset.}
For the first ten primes $t_i$, take independent copies $C_i$ of $C$
and apply Lemma~\ref{mix} to ten copies of $E$ with coefficients
$t_i C_i$. By Lemma~\ref{trim} and~\eqref{prefix}, conditional on the
coordinates at earlier primes, the first $j$ digits at $p$ are
uniform on at least $D^{1-\delta}$ strings. Since multiplication by
$t_i$ preserves~\eqref{atom}, we can take
$\alpha_i(D)=D^{-1+\delta}$ and $\rho_i(D)=p^{-1/3}D^{-\beta/6}$.
Recalling that $\delta=\beta/12$, we get
\[
  H_D\le D^\delta\big(p^{-1/3}D^{-\delta}\big)^9
    =p^{-3}D^{-8\delta}.
\]
Since $p^{-\delta}\le\exp(-L^{1/3}/12)$, summing over $j$ gives
$O(p^{-3})$. The error in Lemma~\ref{mix} is therefore
$O(\sum_{p\ge n^\beta}p^{-3/2})=o(1)$.

We can thus choose the multipliers so that $\sum_{i=1}^{10}t_i C_i E$
contains more than $M/2$ residues modulo $M$. Choose the other ten
multipliers in the same way. The sum of the two sets is
$\mathbb{Z}/M\mathbb{Z}$, since two sets of more than $M/2$ residues
intersect after every translation and reflection.
Since $S'\equiv a_0+UE\Mod{UM}$, we obtain
\[
  \Sigma\equiv a_0\sum_{i=1}^{20}t_i C_i+U\mathbb{Z}\Mod{UM}.\qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{finish}

Let $n$ be sufficiently large and suppose that $\prm{n}\mid N\mid n!$.
Write $N=FP$ with $P=\prm{n}$. The prime factors of $F$ are
at most $n/2$, since larger primes occur only once in $n!$.
We will first represent residues modulo divisors of $F$,
choosing the radices in reverse order as in Section~\ref{powers}.
To pass from a congruence modulo $D_0$ to an equality, we
will add multiples of $D_0$ with no prime factor above $n/2$.
We therefore impose the following restriction on the summands.

\begin{lemma}\label{representatives}
For each $D_0\mid F$ every residue modulo $D_0$ has a representative
$0\le W\le D_0e^{2T}$ which is a sum of $O(L^2)$ distinct divisors
of $N$. Each summand is either smaller than $D_0$ or divisible by
a prime greater than $n/2$.
\end{lemma}

\begin{proof}
Let $D$, initially $D_0$, be the product of the radices still
to be chosen. We will apply Lemma~\ref{cosetsums} with $\beta$
proportional to $\log D$. The resulting bound on the number
of summands per digit increases as $D$ decreases.

\medskip
\noindent\emph{Choice of the radices.}
For $2\le u\le n$ we have
\[
  \sum_{\substack{p\mid D\\p\le u}}v_p(D)\log p
  \le n\sum_{p\le u}\frac{\log p}{p-1}\ll n\log u
\]
by partial summation and the prime number theorem. Each prime
above $n/4$ occurs at most three times in $n!$, so these primes
contribute $O(n)$ to $\log D$.

Fix a sufficiently large absolute constant $C_0$. While
$\log D>C_0nL^{2/3}$, put
\[
  \beta=\frac{\log D}{C_0nL}.
\]
Then $L^{-1/3}<\beta\le1$ and the primes below $n^\beta$ contribute
at most $\frac{1}{2}\log D$. Thus the contribution from
$[n^\beta,n/4]$ exceeds $T=\theta n$. Adjoin prime factors of $D$
in this interval until the logarithm of their product $B$ first
reaches $T/2$. Each factor increases the logarithm by at most $L$,
so $T/2\le\log B\le T$.

Apply Lemma~\ref{cosetsums} with $20$ previously unused primes
$t_i\in(n/2,n]$. Take the resulting $M$ as the last radix of $D$
and replace $D$ by $D'=D/M$. Each step decreases $\log D$ by at
least $T/8$. Since $\log D_0\le nL$, there are $O(L)$ steps and
hence enough primes $t_i$.

\medskip
\noindent\emph{Representatives modulo $D_0$.}
Let $D_*$ be the final modulus. Use $0,\ldots,D_*-1$ as its
representatives. Since $\log D_*\le C_0nL^{2/3}$,~\eqref{ordinary}
expresses each as a sum of $O(L^{5/3}\log L)=O(L^2)$ distinct
divisors of $D_*P_0$.

Now reverse the steps. Given representatives $W'$ modulo $D'$, form
\[
  W=W'+(D'/U)Z,\qquad Z\in\Sigma.
\]
By~\eqref{coset} these sums represent all residues modulo $D$.
Inductively, $W'\le D'e^{2T}$, so
$0\le W\le2D'e^{2T}\le De^{2T}$. The new terms divide $N$ since
$D'/U\mid F$ and the terms of $Z$ divide $P$. Their primes $t_i$
distinguish them from all earlier terms, since no $t_i$ divides $F$
or $P_0$ and we use different primes at different steps. Hence
the only summands without a prime factor above $n/2$ come from
the representative modulo $D_*$. Each is less than $D_*\le D_0$.

\medskip
\noindent\emph{Number of summands.}
Lemma~\ref{cosetsums} contributes $O(L\log(2/\beta))$ summands
at each step. The improvement over Proposition~\ref{near} follows
from the integrability of $\log(2/\beta)$ at zero.

Indeed, putting $\beta'=(\log D')/(C_0nL)$, we have
$\beta-\beta'\ge\theta/(8C_0L)$ and the intervals
$[\beta',\beta]$ have disjoint interiors. Since $\log(2/t)$
decreases with $t$, the total number of terms added by
Lemma~\ref{cosetsums} is
\[
  \ll L\sum_{\mathrm{steps}}\log(2/\beta)
  \ll L^2\sum_{\mathrm{steps}}\int_{\beta'}^\beta\log(2/t)\,dt
  \le L^2\int_0^1\log(2/t)\,dt\ll L^2.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Lemma~\ref{greedy} every $N$ under consideration is practical,
so we may assume that $n$ is sufficiently large. For $1\le R\le N$
write $R=Fz+y$ with $0\le y<F$. By Proposition~\ref{primorial}
we can represent $Fz$ by $O(L^2)$ distinct divisors of $N$, all
at least $F$. It remains to represent $y$.

We may assume $y>0$. Starting with $1$, adjoin prime factors
of $F$ until the product $D_0$ first satisfies $y/D_0\le e^{4T}$.
This is possible since $y<F$. If $D_0=1$, put $W=0$. Otherwise,
as each prime factor is less than $e^T$, we have
\begin{equation}\label{margin}
  e^{3T}\le y/D_0\le e^{4T}.
\end{equation}
In this case take $W\equiv y\Mod{D_0}$ by Lemma~\ref{representatives}.
Then $W/D_0\le e^{2T}$, so~\eqref{margin} gives
$1\le(y-W)/D_0\le e^{4T}$. The same inequalities hold when
$D_0=1$.

By Proposition~\ref{local} with $m=\lfloor n/8\rfloor$, the
quotient is a sum of $O(L\log L)$ distinct divisors of $P_0$.
Multiplying by $D_0$ gives divisors of $N$ which are at least
$D_0$ and have no prime factor greater than $n/2$. By
Lemma~\ref{representatives} none of them occurs in the sum for
$W$. This gives a representation of $y$ by $O(L^2)$ distinct
divisors of $N$. Since $y<F$, none occurs in the sum for $Fz$.
\end{proof}

\section{Closing remarks}

For squarefree moduli, Vinnor~\cite[Proposition~4.1 and Remark~4.2]{V}
estimated the increase in entropy upon adjoining one summand.
Here we use~\eqref{count} to select the sets $E_i$ before
averaging over the coefficients. The weights in~\eqref{weights}
then give a bound at each prime separately. For prime powers the
same count allows us to fix initial digits so that~\eqref{prefix}
holds at every length.

In an in-preparation companion paper~\cite[Section~2]{lower} we count
the choices for successive summands by counting their complementary
divisors. This gives a recurrence whose length bounds the number
of summands from below for almost every integer in $[1,N]$.
For $N=\prm{(2m)}$ we relate the increments to the number
of products in~\eqref{family} (see~\cite[Section~9]{lower}).

It remains open whether $O(\log m)$ summands suffice throughout
$1\le y\le e^{am}$ in Proposition~\ref{local}. The exceptional set
in~\cite[Theorem~1]{lower} could contain this entire interval.
By changing the initial value in the recurrence we show
in~\cite[Section~9]{lower} that, for fixed sufficiently small
$a>0$, all but $o(e^{am})$ positive integers up to $e^{am}$
require $\gg\log m$ divisors of $\prm{(2m)}$, even with repetitions.
Thus such a bound would be best possible in order of magnitude.

\section*{Acknowledgments}

This work was conducted while I was visiting the Technological
Innovation, Entrepreneurship, and Strategic Management (TIES) Group
at the MIT Sloan School of Management; I greatly appreciate their
hospitality.

\section*{Use of generative AI}

I used LLMs to assist with exploration, computation, analysis, and
synthesis in the preparation of this article, especially GPT-6.3~Astra,
Claude Opus~5.5, and Gemini~4~Neon (all accessed in part via Poe
with the support of Quora, where I am an advisor). In particular,
GPT-6.3~Astra---acting in a role much akin to that of an abstract
computer algebra system or solver---developed the mechanism for
removing the $\log\log$ factor. Mira Dot (OpenAI) provided helpful
research assistance, commentary, and synthesis. The choice of problem,
overall approach, and final written form are my own; and of course
any errors remain my responsibility.

Interestingly, I was not previously familiar with the specific
theoretical computer science references cited in Sections~\ref{choices}
and~\ref{trees}. I had originally worked out the arguments directly;
LLMs subsequently identified both the analogy with the leftover hash
lemma and the correspondence between the combinatorial counting argument
and earlier results on games.

\end{document}